\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=1in,bottom=1in,headsep=.19in]{geometry}
\usepackage{amsmath,amssymb,amsthm,libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},
 pdftitle={A pentagonal correction to the quadratic bound for shared prices},
 pdfsubject={Distances and shared prices on marked configurations},
 pdfkeywords={pentagonal inequality, CAT(0), graph tensors, quadratic bound}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiter}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapdelimiter{parenleft}{0028}\mapdelimiter{parenright}{0029}
  \mapdelimiter{bracketleft}{005B}\mapdelimiter{bracketright}{005D}
  \mapdelimiter{braceleft}{007B}\mapdelimiter{braceright}{007D}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationtext.1}{2211}
\fi
\allowdisplaybreaks[1]
\begin{document}
\title[A pentagonal correction to the quadratic bound]{A pentagonal correction to the quadratic bound\\ for shared prices}
\author{Josh Winters}
\address{FriendMachine}
\date{31 December 2026}

\begin{abstract}
Mark three positive and two negative sites in a finite configuration
in a $\mathrm{CAT}(0)$ space. Write $e$ for the sum of the four
within-group distances minus the six cross distances. We give
a correction to the quadratic bound for a shared price satisfying
explicit assumptions on restrictions and directed comparison matrices.
For a probability law $p$ let $x$ and $y$ be the smallest individual
masses in the respective groups. If there are at most six sites,
or at most half the mass lies outside the marks, the price exceeds
or equals the quadratic bound $2p^\top Dp$ plus $4xy e$.
The estimate treats one choice of signs at a time. Its geometric
part is a five-point inequality independent of the price assumptions.
We use the strict pentagon inequality and prove the refinement by segment comparison and a finite polynomial calculation
with rational certificates.
\end{abstract}
\maketitle

\section{Introduction}
For the distance matrix $D$ of a finite configuration, the mean
distance between two independent samples of law $p$ is $p^\top Dp$.
In the spectral approach to graph tensors a shared price $P$ bounds
twice this quantity for every law. We ask when one can quantify
the slack using five marked sites. Label them $1,2,3,a,b$, with
the first three positive and the last two negative. The pentagonal
inequality says that the sum of the distances within the groups is
at most the sum across them. Write $e$ for the difference, in that
order. For prices satisfying the hypotheses of Section~\ref{sec:price} we obtain
\[
 P\ \ge\ 2p^\top Dp+
   4\min\{p_1,p_2,p_3\}\min\{p_a,p_b\}\max\{e,0\}.
\]
It applies to arbitrary masses through six sites, and in any order
when the five marks carry at least half the mass.
Theorem~\ref{thm:price} gives the precise hypotheses. In particular,
the additional term is strictly positive whenever all five masses
are positive and the pentagonal inequality fails.

\subsection{Strict improvement after optimizing the law}
Take the Euclidean product of two metric tripods, with arms
$(24,24,24)$ and $(10,10,143)$. This product of trees is
$\mathrm{CAT}(0)$. Place each of the six tips over the center of
the other tripod. Mark the first three tips positive and the two
short tips of the second tripod negative. The within-group distances
are $48$ and $20$, all cross distances are $26$, and the unmarked
tip is at distances $145$ and $153$ from the respective groups.
Thus $e=8$. For fixed total masses $a'$ and $b'$ on the two groups,
equalizing the individual masses in each group maximizes the mean
distance, since it minimizes the sum of squares within each group.
At those masses
\[
 p^\top Dp/2
 =145a'+153b'-129(a')^2-272a'b'-148(b')^2.
\]
The Hessian is negative definite with determinant $2384$.
The maximum occurs at $(a',b')=(1304,34)/2384$, so the theorem
requires a price at least $32(a'/3)(b'/2)=2771/66603$ above
$\max_q 2q^\top Dq$. In particular the all-law quadratic bound
alone cannot give the conclusion for this distance table.

\subsection{An edge interpretation}
Put $\sigma_i=1$ on the positives, $-1$ on the negatives
and zero elsewhere. For $0\le t'\le4xy$ consider the edge weights
\[
 W_{ij}=4p_ip_j+t'\sigma_i\sigma_j \qquad (i<j).
\]
They remain nonnegative, and each cut has weight at most its
original weight. Indeed the change across a cut $S$ is
$t'k(1-k)\le0$ with $k=\sum_{i\in S}\sigma_i$ an integer.
The change in $\sum_{i<j}W_{ij}D_{ij}$ is $t'e$, so our estimate
bounds this entire family of objectives by $P$.

\subsection{Scope}
Zhou's weighted graph question \cite[Problem 8.2]{Zhou} concerns
a comparison with three-block values for all objectives. Wang,
Cao, Li and Gao \cite{Wang} study the weighted problem, including
the geometry of uniform laws on six sites. Tomar \cite{Tomar}
treats, among other cases, simple graphs on at most six vertices.
Our object is a bound on one configuration and one law.
We isolate the extra price properties used beyond the quadratic
inequality and do not derive them here for tensor spectral points.
The estimate cannot be added over different markings without
further work. In particular we obtain no general weighted
six-vertex theorem.

\subsection{Method}
The strict pentagon comparison of \cite{strict} gives a geometric
parameter $\tau>e$ when $e>0$. In the proof of
Theorem~\ref{thm:price} we assume a strict failure at a maximizing
law. We compare rows at two laws, moving mass from the negative
pair to the positive triple. A second comparison keeps some of the
original masses in place. Together they force a failure of a
purely geometric inequality, Lemma~\ref{lem:geometric}. We prove
that lemma first. Its proof retains the contribution of the
negative masses even when the smaller of two possible rates
vanishes. The certificates verify the resulting inequalities
throughout continuous ranges of shapes.

\section{Comparison on a marked pentagon}\label{sec:geom}

Let $D$ be the distance table of five marked points in a $\mathrm{CAT}(0)$ space.
We call $1,2,3$ positive tips and $a,b$ negative sites. The signs specify the
partition used to compute the excess
\[
 L=D_{ab},\qquad
 e=L+\sum_{i<j}D_{ij}-\sum_i(D_{ia}+D_{ib}).
\]
Here and below the sums run over positive indices, and $i,j,k$ denote
distinct members of the triple. Throughout this section assume $e>0$.
We use lengths in the original units.

\subsection{Detours and slacks}
Write
\[
\begin{aligned}
 C_i&=(D_{ia}+D_{ib})/2, & t_i&=C_i-L/2,\\
 d_i&=D_{ia}-D_{ib}, & \ell_i&=(L+d_i)/2,\\
 X_i&=(D_{ja}+D_{ka}-D_{jk})/2, &
 Y_i&=(D_{jb}+D_{kb}-D_{jk})/2,\\
 s_i&=X_i+Y_i=C_j+C_k-D_{jk}, & q_i&=X_iY_i .
\end{aligned}
\]
Thus $2t_i$ is the detour from $a$ to $b$ through $i$, and $X_i,Y_i$
are half the triangle slacks for the opposite pair. In particular
$t_i,X_i,Y_i\ge0$. Put $c=e/2$. Summing the slacks and solving the
distance identities give
\[
\begin{gathered}
 L=e+\sum_i s_i,\qquad
 \ell_i=c+Y_i+X_j+X_k,\qquad L-\ell_i=c+X_i+Y_j+Y_k,\\
 D_{ia}=t_i+\ell_i,\quad D_{ib}=t_i+L-\ell_i,\quad
 D_{jk}=r_j+r_k,\qquad r_i=t_i+s_i+c.
\end{gathered}
\]
Consequently $0<\ell_i<L$ and $r_i>0$, so all five points are distinct.

Order the positives by detour and write
\[
 t=t_1,\qquad m=t_2=t+\Delta_t{},\qquad n=t_3=m+z,\qquad \Delta_t{},z\ge0.
\]
Put $s=\min(s_1,s_2)$, $g=|s_1-s_2|$ and $w=s_3$. In case $0$ take
$(s_1,s_2)=(s,s+g)$ and in case $1$ take $(s_1,s_2)=(s+g,s)$.
We use
\[
\begin{gathered}
 J=\sum_{i<j}r_i r_j,\qquad h=\frac{r_1r_2r_3}{J}
     =\left(\sum_i\frac1{r_i}\right)^{-1},\\
 \tau=h\left(2-\sum_i\frac{s_i}{r_i}\right),\qquad
 Q=t+c-h,\qquad G=J(\tau-e).
\end{gathered}
\]

The common geometric input is comparison through a point at fraction
$\lambda$ from $a$ to $b$. For $0\le\lambda\le1$ let $\mathcal D_i(\lambda)$
be the nonnegative Euclidean comparison distance given by
\begin{equation}\label{eq:segment}
\begin{aligned}
 \mathcal D_i(\lambda)^2&=(1-\lambda)D_{ia}^2+\lambda D_{ib}^2
                         -\lambda(1-\lambda)L^2,\\
 D_{jk}&\le \mathcal D_j(\lambda)+\mathcal D_k(\lambda).
\end{aligned}
\end{equation}
The inequality follows by bounding both parts of the path in the
space by the corresponding comparison distances.

\begin{lemma}\label{lem:common}
We have $s_i>0$, $\tau>e$ and hence $G>0$. For every choice
$0\le \rho_i<1$ with $\sum_i\rho_i=1$,
\begin{equation}\label{eq:weighted}
 \sum_i\frac{\rho_i^2}{1-\rho_i}t_i-e\ge0.
\end{equation}
In particular $t_i>0$, $t+m+n\ge6e$, $tm\ge e^2$ and $m\ge e$.
For $x,y\ge0$ we have $x^2t+y^2m-2xye\ge0$.
\end{lemma}

\begin{proof}
The strict pentagon inequality \cite[(1)]{strict} gives $\tau>e$ with
exactly these tripod lengths, and \cite[Appendix B]{strict} gives
$s_i>0$. Apply the common-segment bound \cite[(A1)]{strict} on the
three comparison triangles, rescaling its unit segment to length $L$.
Its half-detours are our $t_i$ in these units. By \eqref{eq:segment}
the positive perimeter $2L+2\sum_i t_i+e$ is at most
$2L+\sum_i(2+\rho_i^2/(1-\rho_i))t_i$. This gives
\eqref{eq:weighted}. Uniform weights give the sum bound. If $t_i=0$,
letting $\rho_i$ tend to one contradicts $e>0$. With $\rho_i=0$ and
$\rho_j:\rho_k=\sqrt{t_k}:\sqrt{t_j}$ the weighted sum is
$\sqrt{t_jt_k}$. In particular $m^2\ge tm\ge e^2$, and the last
inequality follows by the arithmetic-geometric mean inequality.
\end{proof}

\subsection{A common point for two comparisons}
The typewriter labels below identify the polynomials used in the certificate.
The following proof uses the same point of $[a,b]$ for the two
distances from tip $i$. This allows the two other slacks to enter
through their sum.

\begin{lemma}\label{lem:proj}
For every $i$ the following expressions are nonnegative.
\[
\begin{aligned}
 \text{\texttt{proj}}\quad &4\big[t_i(s_j+s_k)-(c+X_i)(c+Y_i)\big],\\
 \text{\texttt{u}}\quad &4t\sum_i s_i-e^2 .
\end{aligned}
\]
\end{lemma}

\begin{proof}
Write $\Sigma_i{}=s_j+s_k$, $\eta=(X_j+X_k)/\Sigma_i{}$, $A=c+Y_i$, $B=c+X_i$.
Then $\ell_i=A+\eta \Sigma_i{}$ and $L-\ell_i=B+(1-\eta)\Sigma_i{}$. Put
$m_l(\lambda)=(1-\lambda)D_{la}+\lambda D_{lb}$. By
\eqref{eq:segment}, $\mathcal D_l(\lambda)\le m_l(\lambda)$ since
$|d_l|\le L$. Averaging the paths from $i$ to $j,k$ gives
\[
 \mathcal D_i(\lambda)\ge
 \frac{D_{ij}+D_{ik}-m_j(\lambda)-m_k(\lambda)}2
 =t_i+(1-\lambda)A+\lambda B=:U(\lambda).
\]
At $\lambda=\eta$, substituting $\ell_i$ in \eqref{eq:segment} yields
\[
 \mathcal D_i(\eta)^2-U(\eta)^2
 =4\eta(1-\eta)(t_i \Sigma_i{}-AB).
\]
This proves the first assertion if $0<\eta<1$. For $\eta=0$ the
difference of squares vanishes at zero and has right derivative
$2(t_i-A)\Sigma_i{}-4AB\ge0$ there, again giving $t_i\Sigma_i{}\ge AB$. Exchanging
$a,b$ covers $\eta=1$. Now take $i=1$ and use $AB\ge c^2$.
\end{proof}

\subsection{Polynomial forms of segment comparison}
To record the dependence on the two negative sites, put
\[
 \theta_i=\frac{X_i-Y_i}{s_i},\qquad
 p_i=1-\theta_i^2,\qquad E_i=(\theta_j+\theta_k)^2.
\]
Here $p_i$ is an auxiliary scalar, independent of any probability
law in the price application. We have $q_i=s_i^2p_i/4$ and
\[
 d_i=s_j\theta_j+s_k\theta_k-s_i\theta_i,\qquad
 \theta_j\theta_k=(E_i+p_j+p_k-2)/2.
\]
Thus any quadratic form in the $\theta_i$ is affine in the six
variables $p_i,E_i$. For $-1\le u\le1$ abbreviate
\[
 \Lambda_l=(L^2-d_l^2)/4,\quad
 m_l=C_l-u d_l/2,\quad R_l=\mathcal D_l((1+u)/2).
\]
In particular
\begin{equation}\label{eq:tilted}
 R_l^2=m_l^2-(1-u^2)\Lambda_l
       = C_l^2-\Lambda_l-uC_ld_l+u^2 L^2/4 .
\end{equation}

\begin{lemma}\label{lem:angles}
We have $0\le p_i\le1$ and $0\le E_i\le4$. The following expressions
are nonnegative, with $j<k$, $l\in\{j,k\}$, and $\gamma>0$.
\[
\begin{aligned}
 \text{\texttt{aux}}\quad&
 1-p_i,\quad \sum_i(p_i+E_i)-3,\quad \sum_i(2p_i+E_i)-4,\\
 \text{\texttt{tri}}\quad& (\theta_j-\theta_k)^2,\\
 \text{\texttt{flip}}\quad&
 1+\theta_j\theta_k-\theta_i\theta_j-\theta_i\theta_k,\\
 \text{\texttt{cat}}\quad&
 (1+\gamma)R_j^2+(1+1/\gamma)R_k^2-D_{jk}^2
 \qquad(u=0,\theta_i),\\
 \text{\texttt{mid}}\quad&
 2s_i C_j C_k-\Lambda_j C_k-\Lambda_k C_j,\\
 \text{\texttt{one}}\quad&
 s_i(2C_l-\theta_i d_l)-\Lambda_l .
\end{aligned}
\]
\end{lemma}

\begin{proof}
We have $|\theta_i|\le1$. The two sums with their constants
subtracted equal $(\sum_i\theta_i)^2$ and
$2(1+\sum_{i<j}\theta_i\theta_j)$, respectively. The latter and
the \texttt{flip} expression are affine in each variable separately
and take nonnegative values at all eight sign vectors. This proves
their nonnegativity on the cube.

For \texttt{cat}, square \eqref{eq:segment} and bound
$2R_jR_k$ by $\gamma R_j^2+R_k^2/\gamma$. Also $m_l>0$ and
\eqref{eq:tilted} gives $m_l-R_l\ge (1-u^2)\Lambda_l/(2m_l)$.
Since $d_j+d_k=2s_i\theta_i$, the same path gives
\[
 s_i(1-u\theta_i)=m_j+m_k-D_{jk}
 \ge\frac{1-u^2}{2}\left(\frac{\Lambda_j}{m_j}
                         +\frac{\Lambda_k}{m_k}\right).
\]
Taking $u=0$ proves \texttt{mid}. For $|\theta_i|<1$ take
$u=\theta_i$, cancel $1-u^2$ and retain one summand to prove
\texttt{one}. At $\theta_i=\pm1$, divide by $1-u^2$ first and let
$u$ tend to $\theta_i$ from the interior. The left side tends
to $s_i/2$, which suffices.
\end{proof}

\subsection{A single pair}
Fix $j<k$ with complementary index $i$ and use the local notation
\[
\begin{aligned}
 T&=t_jt_k,\qquad H=L+t_j+t_k,\qquad q=q_i,\\
 M&=(X_j+Y_k+c)(X_k+Y_j+c)-q\\
  &=c(c+s_j+s_k)-q
    +\tfrac14\big[(s_j+s_k)(s_jp_j+s_kp_k)+s_js_kE_i\big].
\end{aligned}
\]
The last identity follows by expanding the product. In particular the
following polynomials are again affine in the six auxiliary variables.

\begin{lemma}\label{lem:pair}
For $0<y<1$ and $v>0$ the following expressions are nonnegative.
\[
\begin{aligned}
 \text{\texttt{P}}\quad& T-M,\\
 \text{\texttt{H}}\quad&
 T[yH+(1-y)s_i]-HM+(1/y-1)qL
   +\frac{(1-y)^2}{4y}q(t_j+t_k),\\
 \text{\texttt{Y}}\quad&
 s_iT-HM-(1+v)qL
   +\tfrac14 s_i(1+p_i)[vLH+(v+1/v)T],\\
 \text{\texttt{V}}\quad&
 s_iT-H[(v-v^2/2)M-v^2Ls_i p_i/4]\qquad (v\le1),\\
 \text{\texttt{K}}\quad&
 s_iT-HM-qL+Hq/v+vT(L+t_j).
\end{aligned}
\]
\end{lemma}

\begin{proof}
The pair comparison \cite[(B9)]{strict}, rescaled to base length $L$,
gives
\[
 H^2(T-M)\ge(A-B)^2,\quad
 A=\sqrt{T(H-X_i)(H-Y_i)},\quad B=\sqrt{q(LH+T)} .
\]
This comparison includes the case in which the unfolded straight
segment misses $[a,b]$. It gives \texttt{P}, the Ptolemy bound.
For \texttt{H}, use
$(A-B)^2\ge(1-y)A^2+(1-1/y)B^2$. After division by $H$,
the coefficient of $qT/H$ in the upper bound for $HM$ is
$(1-y)^2/y$. Use $T/H\le(t_j+t_k)/4$.

For \texttt{Y} and \texttt{K} expand the square to obtain
\[
 HM\le s_iT-qL-2qT/H+2AB/H .
\]
The arithmetic mean bound on $\sqrt{(H-X_i)(H-Y_i)}$ gives
\[
 2AB/H\le (1-s_i/(2H))\sqrt q\,[v(LH+T)+T/v].
\]
Use $\sqrt q\le s_i(1+p_i)/4$ on the positive terms.
The term $-vLs_i\sqrt q/2$ is at most $-vLq$.
Dropping the other negative corrections gives \texttt{Y}.
Alternatively,
\[
 2AB/H\le2\sqrt{Tq(LH+T)}
     \le Hq/v+vT(L+T/H).
\]
Since $T/H\le t_j$, this gives \texttt{K}.

Finally, for the pentagon scaled by $1/L$, put
$x'=X_i/L$, $y'=Y_i/L$, $m'=M/L^2$. The dimensionless quantity
of \cite[(4)]{strict} is zero for $m'\le0$ and otherwise equals
\[
 \omega_i=\frac{(m')^2}{(\sqrt{x'(y'+m')}+\sqrt{y'(x'+m')})^2}.
\]
Equations (4) and (5) there give, for $0<v\le1$,
\[
 \frac{T}{L^2}\ge\omega_i\frac{H}{L},\qquad
 \frac{s_i}{L}\omega_i\ge
 (v-v^2/2)\frac{M}{L^2}-v^2\frac{q}{Ls_i}.
\]
Combine these and use $q/s_i=s_i p_i/4$ to obtain \texttt{V}.
\end{proof}

\section{A geometric inequality for the correction}\label{sec:test}
Keep the notation of Section~\ref{sec:geom}. Define
\[
\begin{aligned}
 B&=2m+L+e, & u_0&=\frac{z}{B+z},\\
 K_0(u)&=2\Delta_t{}+2u(\Delta_t{}+g), & K_1(u)&=\frac{2m-e}{3}+u\frac{2m-e+w}{6}.
\end{aligned}
\]
The relevant dimensionless quantities are
\[
 R=\tau/e-1,\qquad r_*=\max\{0,(6R-1)/16\},\qquad x_*=R-3r_*.
\]
The two rates $K_i$ will bound the cost of changing the law in
Section~\ref{sec:price}. The following statement only involves the
distance data of
Section~\ref{sec:geom}.

\begin{lemma}[Geometric test]\label{lem:geometric}
Take five points in a $\mathrm{CAT}(0)$ space with $e>0$,
labelling the positives so that $t_1\le t_2\le t_3$. Assume
\[
 2\tau<5e,\qquad 6Q+3\tau<8e .
\]
Then for $u_0\le u\le1$,
\begin{equation}\label{eq:geometric}
 \tau+Q+u(Q+s)+x_*\min\{K_0(u),K_1(u)\}+3r_*K_1(u)\ \ge\ 2e .
\end{equation}
If $L\ge3e$, the conclusion holds on $[0,1]$ for $z/B\le1/4$
and on $[1/5,1]$ for $z/B\ge1/4$.
\end{lemma}

We use the comparisons of \cite{strict} as specified in
Section~\ref{sec:geom} and summarized in the appendix.
In particular $G>0$. The main issue is the choice of
endpoint. We can decrease the lower endpoint at the cost of keeping
track of which of two affine functions is smaller. This gives extra
inequalities for the coefficients in the calculation. We first derive
the polynomials to check and then give the rational verification.

\subsection{Two gains and the small range}
Write $\kappa=0$ for $(s_1,s_2)=(s,s+g)$ and $\kappa=1$ for
$(s_1,s_2)=(s+g,s)$. Here $F_i$ is indexed by branch.
For branches $i=0,1$ put
\[
 \begin{aligned}
 M(u)&=2e-\tau-Q-u(Q+s),\\
 F_i(u)&=K_i(u)G-eJ M(u),\\
 A_i(u)&=x_*K_i(u)+3r_*K_1(u)-M(u).
 \end{aligned}
\]
Thus $F_i/(eJ)=R K_i-M$ is the difference with the unadjusted
gain, while $A_i$ uses the adjusted gain of \eqref{eq:geometric}.
Here $0<R<3/2$, so $x_*=\min\{R,(3-2R)/16\}>0$.
Both differences select the same cheaper branch at each $u$.
Their minima over the two branches satisfy
\[
 \min_i A_i(u)\ \ge\ \min_i F_i(u)/(eJ),
 \qquad A_1(u)=F_1(u)/(eJ).
\]
Indeed $x_*+3r_*=R$ and $r_*\ge0$.

By Lemma~\ref{lem:common}, $tm\ge e^2$, so $m\ge e$ and
$m+9t\ge6e$. In particular $2m-e\ge9\Delta_t{}/5$. Hence both rates
are nonnegative, nondecreasing and at least $3(2+u)\Delta_t{}/10$ on $[0,1]$.
For $L\le3e$ we check the weaker gain $3(2+u)\Delta_t{}R/10$ at
$u=N/D$ with $(N,D)=(z,B+z),(1,1)$. The cleared targets are
\begin{equation}\label{eq:small-target}
 -10eJD M(N/D)+3(2D+N)\Delta_t{}G .
\end{equation}
The first three rows of Table~\ref{tab:checks} below verify their
nonnegativity. For $\kappa=0$ the first endpoint suffices since
$Q+s=r_1-h>0$. Affine interpolation gives \eqref{eq:geometric}.

\subsection{Choosing an endpoint in the large range}
Call $0\le z/B\le1/4$ the bounded region, with $v=0$,
and $z/B\ge1/4$ the terminal region, with $v=1/5$.
In each region $v\le u_0$. Suppose \eqref{eq:geometric} fails
somewhere on $[v,1]$. Choose a branch $i$ and an endpoint $u$
as follows.
\begin{itemize}
\item In the bounded region minimize $A_i(u)$ over both branches
and both endpoints.
\item In the terminal region minimize $F_i(u)$ over the same four
choices.
\end{itemize}
Break ties arbitrarily, since the derivative tests are weak.
The selected minimum is negative by affinity and the comparison
of gains. In either region
\[
 K_{1-i}(u)-K_i(u)\ge0\quad(\text{\texttt{cmp}}),\qquad F_i(u)<0 .
\]
The two branches must use the same $v$ for this comparison.
For both endpoints write $d=t+c+s$.

\paragraph{Upper endpoint.}
If $u=1$, nondecreasing gains give $Q+s\le0$. In branch 1
we also have $-F_1'\ge0$ (\texttt{dir}). We use no derivative
test for branch 0 here. Then $h\ge d$ and
$h<r_1$, forcing $\kappa=1$. Since $1/r_j+1/r_k\le1/d$
for any distinct $j,k$, we get $(r_j-d)(r_k-d)\ge d^2$.
Thus the following polynomials are nonnegative, in order
\texttt{mon}, \texttt{by}, \texttt{gy}, \texttt{hy},
\[
 J(h-d),\qquad \Delta_t g-d^2,\qquad g(r_3-d)-d^2,\qquad \Delta_t{}(r_3-d)-d^2.
\]
The upper records verify $F_i(1)\ge0$ under these conditions.

\paragraph{Lower endpoint.}
If $u=v$, we have $F_i'\ge0$ (\texttt{pos}) in the terminal
region and also in branch 1 of the bounded region. Further,
$M(v)>0$ and $\tau>e$ imply
\[
 h>D_v=t-c+\frac{v}{1+v}(s+e).
\]
For $\gamma=(1,1,1)/3,(1,1,0)/2$, the two polynomials
$\sum_j\gamma_j^2r_j-D_v$ (\texttt{negh0}, \texttt{negh1})
are nonnegative since $\sum_j\gamma_j^2r_j\ge h$ by Cauchy--Schwarz.

We also need bounds that retain the adjustment to the gain.
Put $k(u)=\min_i K_i(u)$. There exists $\xi\in[v,\rho]$ with
\[
 M(\xi)> x_* k(\xi)+3r_*K_1(\xi).
\]
In the bounded region take $\xi=v$ and $\rho=1/3$, since we
minimized the adjusted difference there. The upper bound $1/3$
is intentionally loose since $\xi=0$ already works. In the terminal region
use the original point of failure and $\rho=1$.
As $r_1=d+\kappa g$, we have
\[
 Q+s=d-h=h\left(\frac d{r_2}+\frac d{r_3}-\frac{\kappa g}{r_1}\right)
 \ge-\kappa g h/r_1\ge-\kappa g .
\]
The following rows specify upper bounds $M_*$ for $M(\xi)$ and
lower bounds $A,C$ for $k(\xi),3K_1(\xi)$ respectively.
\[
\begin{array}{llll}
 \toprule
 &M_* & A & C\\
 \midrule
 \text{\texttt{mass}}&M(0)+\rho\kappa g & 3\Delta_t{}/5 & 2m-e\\
 \text{\texttt{paid}}&M(v)+(\rho-v)\kappa g h/r_1 & K_i(v)&3K_1(v)\\
 \text{\texttt{fund}}\ \text{(bounded only)}&M(v)&K_i(v)&3K_1(v)\\
 \bottomrule
\end{array}
\]
For \texttt{mass} replace $3\Delta_t{}/5$ by $2\Delta_t{}$ when $v=0$ and $i=0$.
Indeed in this case $2\Delta_t{}=k(0)$. In every row $0\le3A\le C$
and $C\ge e$, by the branch comparison and the bounds on the
rates. It follows that
\[
 M_*>AR+(C-3A)r_*,\qquad M_*>e r_* .
\]
Substituting $16r_*\ge6R-1$ gives two nonnegative polynomials
per row, the second denoted by appending \texttt{0} to the name,
\begin{equation}\label{eq:cost-bases}
 \begin{aligned}
 &16eJM_*-(6C-2A)G-(3A-C)eJ,\\
 &16JM_*-6G+eJ .
 \end{aligned}
\end{equation}
The lower records use these conditions to verify $F_i(v)\ge0$.
In particular, transferring the minimization to the unadjusted
differences in the terminal region costs us the \texttt{fund}
inequalities.

\subsection{Polynomial inputs}
Here are the remaining nonnegative polynomials, with the conventions
for reading the accompanying data. In this calculation $p_i,E_i$
are the six angle variables of Section~\ref{sec:geom}. Use
\[
 Jh=r_1r_2r_3,\qquad JQ=(t+c)J-Jh,\qquad
 J\tau=2Jh-\sum_i s_i r_j r_k
\]
with $j,k$ complementary to $i$. The labels \texttt{tau},
\texttt{reserve} denote $G,J(8e-6Q-3\tau)$. For $L\ge3e$ also
use \texttt{range}, \texttt{max} for $L-3e,J(5e-2\tau)$.

\paragraph{Detours.}
Use $tm-e^2$ (\texttt{tm}) and $t+m+n-6e$ (\texttt{odd}
in the small range $L\le3e$, \texttt{sum} otherwise).
By Lemma~\ref{lem:common}, for a triple normalized to sum one,
say $\gamma$, we may also use
\[
 \sum_{j=1}^3\frac{\gamma_j^2 t_j}{1-\gamma_j}-e.
\]
The three entries always act on $(t,m,n)$ in that order, including
in case 1. After the given letter append the zero-based index in the
corresponding list.
\[
\begin{aligned}
 \text{\texttt{g}}\ (L\le3e)\quad&
 (4,2,2),(5,3,0),(6,2,0),(7,1,0),\\
 & (6,1,1),(5,2,1),(10,3,3),\\
 \text{\texttt{G}}\ (L\ge3e)\quad&
 (4,2,2),(5,2,1),(6,1,1),(6,3,1).
\end{aligned}
\]
Finally $a^2t+d^2m-2ade\ge0$ by $tm\ge e^2$ for $a,d\ge0$.
For \texttt{b}$j$ take $(a,d)=(j+1,7-j)$, $3\le j\le6$.
For \texttt{odd}$j$ take $(j,2)$, $j=2,3,5,8,16$.

\paragraph{Angles and pair comparisons.}
Use the polynomials of Lemmas~\ref{lem:proj}, \ref{lem:pair}
and~\ref{lem:angles}. Append the omitted site $i$ to each site-dependent label
unless specified otherwise. Site indices in the files start at zero.
The labels \texttt{aux0} through \texttt{aux4} are $1-p_i$
in site order, $\sum_i(p_i+E_i)-3$, and $\sum_i(2p_i+E_i)-4$.
Use \texttt{proj} for $4[t_i(s_j+s_k)-(c+X_i)(c+Y_i)]$,
\texttt{P} for $T-M$ in the local pair notation, and
\texttt{tri} for $(\theta_j-\theta_k)^2$.
For \texttt{one} give the omitted site $i$ then the tested site.
For \texttt{cat} append to $i$ the digit 0 or 2 for evaluation
at $0$ or $\theta_i$, then 2 for $\gamma=1$ or 4 for $\gamma=2$.
The coefficient of $R_j^2$ is $1+\gamma$ for the smaller index
$j<k$. For example \texttt{cat224} uses omitted site 3, tilt
$\theta_3$ and $\gamma=2$.

For $j<k$ complementary to $i$, use also the two quadratics
\[
\begin{aligned}
 \text{\texttt{lim}}\quad &s_i t_j-M+q_i/v+v t_j(L+t_j),\\
 \text{\texttt{lj}}\quad &s_i t_j-M+\tfrac14s_i(1+p_i)
                 [v(L+t_j)+t_j/v].
\end{aligned}
\]
These follow by dividing \texttt{K} and \texttt{Y}, respectively,
by $H$, dropping negative terms and using $T/H\le t_j$.
The table gives the possible numerators over 16 for the local
parameter $y$ of \texttt{H} and $v$ of the other pair polynomials.
\[
\begin{array}{lccccc}
 \toprule
 &\text{\texttt{H}}&\text{\texttt{Y}}&\text{\texttt{V}}&\text{\texttt{K}}&
 \text{\texttt{lim}},\text{\texttt{lj}}\\
 \midrule
 L\le3e&2,4,6,12&2,4,8&-&-&-\\
 L\ge3e&4,10,14&2,4,8,16&6,12,16&2,6,12&2,6,12\\
 \bottomrule
\end{array}
\]
In the first row append numerator then site to the letter
(e.g.\ \texttt{H122} uses $12/16$ and site 3).
In the second append site, underscore and numerator.

\subsection{Cells and coordinates}
In each record use seven nonnegative length coordinates.
For \eqref{eq:small-target} these are
\[
 (t,\Delta_t{},z,s,g,w,e-\tfrac12\textstyle\sum_i s_i).
\]
The final coordinate equals $(3e-L)/2$. The two targets have degrees
five at $u_0$ and four at $1$. Each row of \texttt{full\_step\_weights.tsv}
gives $\kappa$, endpoint (0 for $u_0$, 2 for 1),
label, seven monomial exponents in one word and weight in units
of $10^{-9}$.

For the other three files, each header gives $\kappa$, branch,
cone, two interval codes, degree and row count. Each row gives
a selector followed immediately by seven monomial exponents,
a label and a rational weight. The interval codes for upper,
terminal and bounded records are respectively
\texttt{u i}, \texttt{1/4 i}, \texttt{0 1/4}. Write $z=Z+B/4$
in the terminal region and $z=Z$ elsewhere. In the bounded region
use $B/4-z\ge0$ (\texttt{cutz}).

Start from $(t,\Delta_t{},Z,s,g,w,e)$. In each of the 24 increasing
orders of $s,g,w,e$, replace the ordered quantities by cumulative
sums of four free coordinates. This gives a cone with seven rays,
the columns of the map from the free coordinates. A suffix
\texttt{ijk} replaces ray $i$ if $k=0$, ray $j$ if $k=1$,
by their sum, indexing rays from zero. The two children cover
the parent by comparing the coefficients of the two rays.
The exponents in a row always refer to the final free coordinates.
For example, the upper header \texttt{1 0 esgw u i 4 174} selects
$F_0(1)$ in case 1 with $e\le s\le g\le w$. Its first row
\texttt{00100000 tau 399353861/100000000} has selector 0
and monomial $\Delta_t{}$, so it subtracts $(399353861/10^8)\Delta_t{}G$.

For completeness the entire subdivision is given here.
Start with both branches in both cases for each lower region,
and both branches in case 1 for the upper endpoint. Split just
the roots in the table. The symbol $*$ means either digit.
An edge $ij$ gives the two suffixes $ij0,ij1$. A doubled edge
splits child 0 again along the same edge.
\[
\begin{array}{llll}
 \toprule
 &(\kappa,i)&\text{order}&\text{edge}\\
 \midrule
 \text{upper}&(1,1)&\text{\texttt{esgw}}&56\\
             &(1,1)&\text{\texttt{eswg}}&56\ \text{twice}\\
 \text{terminal}&(*,0)&\text{\texttt{egws}}&56\\
 \text{bounded}&(*,0)&\text{\texttt{esgw}}&56\\
             &(0,0)&\text{\texttt{eswg}}&56\\
             &(*,1)&\text{\texttt{egsw}}&06\\
             &(*,1)&\text{\texttt{gesw}}&56\\
             &(0,1)&\text{\texttt{esgw}},\text{\texttt{eswg}}&56\ \text{twice}\\
 \bottomrule
\end{array}
\]

\subsection{Checking the identities}
Start with the target $F$, either \eqref{eq:small-target} or
$F_i$ at the indicated endpoint. Only the latter targets may
be raised from degree four to degree five. In this case write
$y_0,\ldots,y_5$ for the free coordinates in order omitting $Z$,
and $W=\sum_j y_j$. Start with $WF$ and allow special rows
\texttt{mu}$j$ with polynomial $F(W-6y_j)$ and zero exponents.
With their weights $\lambda_j\ge0$, require $\sum_j\lambda_j<1$.
Subtracting these rows leaves $F$ multiplied by
\[
 (1-\textstyle\sum_j\lambda_j)W+6\sum_j\lambda_j y_j>0 ,
\]
since $e>0$ and no split involves $Z$. All other rows
subtract nonnegative quantities at the actual data.

For a polynomial $P$ in these coordinates, define the following
test $\mathcal{C}(P)$ with exact rational arithmetic. Require
homogeneity of the specified length degree and affine dependence
on the six angle variables. For each length monomial collect
its coefficient $a+\sum_j(b_j p_j+c_j E_j)$ and require
\begin{equation}\label{eq:box-min}
 a+\sum_j\min(0,b_j)+4\sum_j\min(0,c_j)\ \ge\ 0.
\end{equation}
This is the minimum over the entire box, so $\mathcal C(P)$
implies $P\ge0$. No compatibility among the minimizing angles
for different coefficients is needed.

Only the bounded record $(\kappa,i)=(0,1)$,
\texttt{esgw-560-560}, uses interpolation. Write $U=B/4$.
The selector \texttt{b} marks common rows at both ends and
allows dependence on $Z$. All other records are direct.

The following list specifies the label families allowed in the
calculation. In every range use \texttt{tm}, \texttt{tau},
\texttt{reserve}, \texttt{aux}, \texttt{P}, \texttt{H}, \texttt{Y}.
For small targets add \texttt{odd}, \texttt{b}$j$, \texttt{g}.
For the three large-range regions add \texttt{sum}, \texttt{range},
\texttt{max}, \texttt{G}, \texttt{odd}$j$, \texttt{proj},
\texttt{tri}, \texttt{mid}, \texttt{one}, \texttt{cat}, \texttt{V},
\texttt{K}, \texttt{lim}, \texttt{lj}, \texttt{cmp} and, only for
degree five, \texttt{mu}. The remaining labels are restricted as
follows, with the suffix 0 also allowed on \texttt{mass},
\texttt{paid} and \texttt{fund}.
\[
\begin{array}{lll}
\toprule
\text{Region}&\text{Both branches}&\text{Branch 1 only}\\
\midrule
\text{Upper }(\kappa=1)&\texttt{mon, by, gy, hy}&\texttt{dir}\\
\text{Terminal}&\texttt{negh0, negh1, mass, paid, pos}&\\
\text{Bounded}&\texttt{negh0, negh1, mass, paid, fund, cutz}&\texttt{pos}\\
\bottomrule
\end{array}
\]
The following pseudocode
gives the test for each cell after checking the list of keys
against the subdivision and small targets.
\begin{quote}\small
\begin{verbatim}
Form P = F or W*F as specified above. Set S[0] = S[1] = 0.
For each row of the cell:
    Require a permitted label and a positive rational weight.
    Form T = weight * length monomial * label polynomial.
    Check length degree and affine angle dependence.
    If direct: require selector 0 (implicit for small targets).
    If direct or selector b: subtract T from P.
    Otherwise:
        Require selector j in {0,1}, no mu, and T free of Z.
        Add T to S[j].
Check the mu restrictions including the sum of their weights.
If direct: check C(P).
Otherwise:
    Require P = A + B1*Z + C2*Z^2 with A,B1,C2 free of Z.
    Check C(-C2), C(A-S[0]), C(A+B1*U+C2*U^2-S[1]).
\end{verbatim}
\end{quote}
In the last line the first degree drops by two. The common
residual $P$ is concave in $Z$, so for $0\le Z\le U$ it is
at least
\[
 (1-Z/U)S[0]+(Z/U)S[1]\ge0.
\]
Indeed $U>0$ and each $S[j]$ is nonnegative at the actual
configuration. The endpoint evaluations are polynomial tests.
The endpoint lengths themselves need not be realizable.

\begin{table}[htbp]
\centering
\caption{Exact checks. The last column counts strictly positive
minima in \eqref{eq:box-min}. All remaining minima are zero.}
\label{tab:checks}
\begin{tabular}{lrrr}
\toprule
Target or region & Cells & Weights & Positive minima\\
\midrule
$L\le3e$, case 0, $u_0$ &1&741&421\\
$L\le3e$, case 1, $u_0$ &1&523&422\\
$L\le3e$, case 1, $1$ &1&180&174\\
Upper &51&3\,841&9\,006\\
Terminal &98&24\,260&23\,355\\
Bounded &107&37\,506&29\,773\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:checks} gives the results.
The pattern for the files is \texttt{finite\_}\allowbreak\emph{region}\allowbreak\texttt{\_weights.tsv}.
Use \texttt{upper}, \texttt{terminal} and \texttt{middle} for the
upper, terminal and bounded regions, respectively.
The checks give \eqref{eq:small-target} in the small range
and contradict $F_i(u)<0$ at every possible selected minimum
in the other range. This proves Lemma~\ref{lem:geometric}.\qed

\paragraph{Recovering weights independently.}
The verification uses no optimization. To generate witnesses
without the files, try each permissible target degree in increasing
order. For each allowed ordinary polynomial of degree $d$ introduce
a nonnegative rational unknown for every monomial of degree
$\deg P-d$ in the seven free coordinates. In the interpolated cell
use common rows with $Z$-degree at most two after multiplication
and separate copies for each endpoint of all rows independent of
$Z$. Include the allowed \texttt{mu} rows. Impose the tests above
as linear constraints, replacing each minimum $\min(0,b)$ by a
fresh variable bounded above by both $0$ and $b$. This is equivalent
for feasibility because all such variables occur with positive
coefficients in \eqref{eq:box-min}. Maximize
$1-\sum_j\lambda_j$ by rational linear programming and accept a
strictly positive optimum. Discard zero weights. Any such solution
suffices, and the counts of nonzero entries and strict minima
can depend on the solution.

\section{A conditional price inequality}\label{sec:price}

Here are the precise assumptions on prices. We state them as finite
matrix conditions so the implication can be checked independently
of any construction of the prices. All restrictions must use the same
distances and units. In a spectral application one must verify the
conditions over the same field, with the same placement and the same
choice of rows in all comparisons.

Let $V$ be a finite set of labels in a $\mathrm{CAT}(0)$ space with
distance matrix $D$. In this section $p$ denotes a probability law, replacing the auxiliary
angle variables, and the symbols for the local comparisons below are
independent of the polynomial labels. Each nonempty restriction $U$ has a price
$\delta(U)$, monotone under inclusion, with $P=\delta(V)$. Assume
the quadratic bound (Zhou's inequality in these units)
\[
 \delta(U)/2\ge p^\top Dp
\]
for every probability $p$ on $U$. We extend vectors by zero when
necessary. On each restriction to distinct sites, temporarily writing
$V$ for that restriction and $P$ for its price, assume the following
at every strictly positive probability $p$. Write $\mathbf e_i$ for a coordinate vector.
\begin{enumerate}
\item The matrix $\Gamma(p)$ of half gradients is continuous on the
open simplex, has $\Gamma_{ii}=0$, and satisfies Euler's identity
$\Gamma p=(P/2)\mathbf1$. There are potentials $f_i$ with
$\Gamma_{ij}\ge D_{ij}+f_j-f_i$ (additive comparison).
The directed triangles $\Gamma_{ij}\le\Gamma_{ik}+\Gamma_{kj}$
hold.
\item For two positive laws $p,q$ and each row $i$, let
$\Delta=\Gamma(p)-\Gamma(q)$. Assume the shifted maximum principle
\[
  p_j>q_j\quad\Longrightarrow\quad
  \Delta_{ij}\le\max_{k:\,p_k<q_k}\Delta_{ik}.
\]
This includes the dummy coordinate $i$ on either side.
\item For every retained set $U$ with at least two elements there
are laws $b^j$ on $U$ and charges $\gamma_j\ge0$ for $j\notin U$
such that simultaneously
\[
 \Gamma(\mathbf e_j-b^j)\le\gamma_j\mathbf1,\qquad
 \sum_{j\notin U}p_j\gamma_j=(P-\delta(U))/2.
\]
\end{enumerate}

\paragraph{Consistency of the assumptions.}
Here is a deliberately loose model for every distance table above.
Fix $d_*$ at least the diameter of the finite configuration. On every restriction of
size $n$ put $P=(n-1)d_*$, $\Gamma_{ii}=0$ and, for $i\ne j$,
\[
 \Gamma_{ij}=\frac{d_*}{2p_j},\qquad f_i=\frac{d_*}{4p_i}.
\]
Euler and directed triangles follow immediately. Additive comparison
uses $1/p_i+1/p_j\ge4$ for $i\ne j$. The quadratic bound follows
from $2(1-\sum_i p_i^2)\le2(1-1/n)\le n-1$. In a column with
$p_j>q_j$ the difference is nonpositive and in a column with
$p_j<q_j$ it is nonnegative. Take $\gamma_j=d_*/(2p_j)$ for each
removed label and any $b^j$ on $U$. Substitution follows from
nonnegativity and the sum of the weighted charges is
$(n-|U|)d_*/2$. This verifies consistency even for the example in
the introduction. It gives neither sharp prices nor a spectral
realization.

\begin{theorem}\label{thm:price}
Under these assumptions mark $X=\{1,2,3\}$ and $N=\{a,b\}$, put
$K=X\cup N$, and let $e$ be their pentagonal excess.
For a law $p$ on $V$ put $x=\min_X p_i$, $y=\min_N p_i$.
If $|V|\le6$ or $p(V\setminus K)\le1/2$, then
\begin{equation}\label{eq:price}
                    P-2p^\top Dp\ge 4xy e .
\end{equation}
\end{theorem}

The conclusion concerns a single choice of the marks. The consistency
example does not establish the hypotheses for a prescribed spectral
price.

We prove the theorem by contradiction. At a maximizing law we first
exclude large negative masses by routing all three positive pairs.
Two comparisons at changing widths then bound the errors on the
marked rows and constrain the masses. Finally we use substitution
at the original widths to derive the shape restrictions and an
inequality opposite to \eqref{eq:geometric}.

\subsection{At a strict failure}
By the quadratic bound we can take $e>0$. Relabel the positive
sites by increasing detour, breaking ties arbitrarily. The five marks are
distinct sites by Section~\ref{sec:geom}. Merge any copies into
representatives, retaining the marks. This preserves the quadratic
value and cannot decrease the minima or increase the outside mass
or price.

Divide distances, prices and rows by $e$, so $e=1$ throughout the
proof. Suppose \eqref{eq:price} fails and maximize
$p^\top Dp+2xy$, fixing each outside mass in the second regime.
For $|V|\le6$ maximize freely. With one outside site the objective
at fixed conditional law on $K$ is $a_1 l^2+2a_2l(1-l)$ for
$l=p(K)$, with $a_1>0$, $a_2\ge0$ at a failure. This is strictly
increasing up to $l=1/2$. Hence, at our maximum, restricting to
the support and writing $O=V\setminus K$, we have
\[
 x,y>0,\qquad H=p(O)\le1/2,\qquad
 r=2y,\qquad \epsilon=xr,\qquad
 0\le \mathcal B(p):=P/2-p^\top Dp<\epsilon .
\]
Here and below $P$ is the price on the current restriction.
For some laws $\eta_X,\eta_N$ on the respective minimizing sets,
\begin{equation}\label{eq:marked-stationary}
 (Dp)_i=c_0-\beta_i\quad(i\in K),\qquad
 \beta=y\eta_X+x\eta_N,\qquad p^\top\beta=\epsilon .
\end{equation}
Indeed in a zero-sum marked direction the one-sided derivative is
twice the minimum pairing with $Dp+\beta$ over those laws.
If the convex set of these vectors on $K$ missed the line of
constants, strict separation would give an increasing direction.

Let $E_{ij}=\Gamma_{ij}-D_{ij}-f_j+f_i\ge0$ and $\omega=Ep$.
Euler gives
\begin{equation}\label{eq:price-errors}
 \Gamma_{ij}=D_{ij}+(Dp)_j-(Dp)_i+E_{ij}+\omega_j-\omega_i,
 \qquad p^\top\omega=\mathcal B(p).
\end{equation}
This holds at every positive law. In particular $E_{ii}=0$.
Write
\[
 V_+=\sum_{i\in X}p_i\omega_i/\epsilon,\qquad
 V_-=\sum_{i\in N}p_i\omega_i/\epsilon,\qquad
 \lambda=V_++V_-<1.
\]
For any subset $I\subseteq V\setminus U$, simultaneous substitution
and Euler give
\begin{equation}\label{eq:partial-transfer}
 q=p-\sum_{j\in I}p_j(\mathbf e_j-b^j)
 \quad\Longrightarrow\quad
 \Gamma q\ge(\delta(U)/2)\mathbf1 .
\end{equation}
Indeed even the sum of all charges weighted by $p_j$ is only
$(P-\delta(U))/2$. We will use the freedom to leave the two
negative masses in place.

By Lemma~\ref{lem:common}, $\tau>1$ and $tm\ge1$, hence $m\ge1$.
Use $\nu=(\mathbf e_a+\mathbf e_b)/2$ and
$\alpha_i=(s_i+\tau)/(2r_i)$ on $X$. Then $\alpha$ is a law and
\begin{equation}\label{eq:price-potential}
 \psi=D(\alpha-\nu),\qquad
 \psi_i=\tau/2\ (i\in X),\qquad \psi_j\ge\tau/2\ (j\in N).
\end{equation}
Indeed $\sum\alpha_i r_i=(L-1+3\tau)/2$ and $D_{ik}=r_i+r_k$
for distinct positives. At $j\in N$ the numbers $D_{ij}-r_i$
have nonnegative pair sums. If one is $-d<0$, their $\alpha$-mean
is at least $(1-2\alpha_i)d\ge-(\tau-1/2)$, using $d\le r_i$ and
$r_i\ge s_i+1/2$. This proves \eqref{eq:price-potential}. Set
$\zeta=\nu^\top\psi-\tau/2=\sum_i\alpha_i t_i-\tau/2\ge0$.

\subsection{Large negative masses}
We give the auxiliary coefficient check used to exclude $y\ge1/4$.
In sums indexed by $i$ on $X$, let $j,k$ be complementary. For any
law $\mu$ on $X$,
\begin{equation}\label{eq:three-detours}
 4\sum_i\mu_j\mu_k\min(X_i,Y_i)\le\zeta+\tau-1/2 .
\end{equation}
For a nonnegative triple $a$ with largest entry first set
$\mathcal L(a)=\max\{a_1,(2a_1+a_2+a_3)/3\}$, permuting when
necessary. Then $4\sum_i\mu_j\mu_k a_i\le\mathcal L(a)$.
Indeed write $a=(u+v+d,u,v)$ or $(u+v+d,u+d,v+d)$ with
$u,v,d\ge0$ according as $a_1\ge a_2+a_3$ or the reverse.
Use $4\mu_i(1-\mu_i)\le1$ and $4\sum_i\mu_j\mu_k\le4/3$.

Put $a_i=2\min(X_i,Y_i)$, $\ell=\mathcal L(a)$, $S=\sum s_i$.
With $c=1/2$ the required nonnegativity of
$J(2\sum_i\alpha_i t_i+\tau-2c-\ell)$ is polynomial since
$J(s_i+\tau)=s_iJ+2r_1r_2r_3-\sum_l s_l\prod_{j\ne l} r_j$
is divisible by $r_i$. Expanding, it suffices to prove
\[
 8t_1t_2t_3+\sum_i W_i t_i+U+\sum_i T_i t_jt_k\ge0,
\]
where
\[
 \begin{aligned}
 W_i&=(s_i-\ell)(S-s_i+2c),\qquad T_i=S+2s_i+4c-\ell,\\
 U&=-s_1s_2s_3+c^2(S+2c)-(\ell+2c)\sum_i(s_j+c)(s_k+c).
 \end{aligned}
\]
The following are expansion instructions for the certificate.
By Lemma~\ref{lem:pair},
$t_jt_k\ge M_i=(X_j+Y_k+c)(X_k+Y_j+c)-X_iY_i$.
Set $h_i'=4X_iY_i/s_i\in[a_i,s_i]$. Then
\[
 4M_i\ge M_i'=4c(S+c-s_i)+(S-s_i)\sum_l h_l'-S h_i'
\]
with difference $4s_js_k(X_j/s_j-Y_k/s_k)^2$.
In $W_i$ replace $\ell$ by $\mathcal L(h')$, decreasing $W_i$
weakly. Use the two parametrizations above for $h'$ in turn
and write $(s_1,s_2,s_3)=h'+(A,B',D')$. With $\rho=(0,1,1)$
and $(2/9,1/2,1/2)$ respectively, expand $W_i+\rho_i M_i'$ for
each $i$. All coefficients in $u,v,d,A,B',D',c$ are nonnegative,
with 103 nonzero coefficients over the six expansions. Since
$\sum_i\rho_i t_i M_i'\le4\sum_i\rho_i t_1t_2t_3\le8t_1t_2t_3$,
this proves
$8t_1t_2t_3+\sum W_i t_i\ge0$ for the original $W_i$.

For $U+\sum T_i t_jt_k$ reorder $a$ independently and now put
$(s_1,s_2,s_3)=a+(A,B',D')$. Use these four rows for $a$,
with multipliers $\sigma$ on the corresponding lines below.
\[
 \begin{array}{c|ccc}
  &a_1&a_2&a_3\\\hline
 1&3u+2v+d&u&u+v\\
 2&3u+v+2d&u&u+v+d\\
 3&u+v+3d&u+d&v+d\\
 4&u+v+d&u+d&v+d
 \end{array}
\]
\[
\begin{aligned}
 \sigma^{(1)}={}&(A,\,4u+v+3B'+D'+4c,\\
                 &\hspace{3em}4u+3v+A+B'+3D'+4c),\\
 2\sigma^{(2)}={}&(2A,\,8u+2v+2d+2A+5B'+2D'+7c,\\
                 &\hspace{3em}6u+4v+5d+2B'+4D'+2c),\\
 \sigma^{(3)}={}&(A,\,2u+v+4d+A+2B'+D'+3c,\\
                 &\hspace{3em}u+2v+3d+B'+2D'+2c),\\
 \sigma^{(4)}={}&(u+v+d+A,\,2u+v+3d+2B'+D'+c,\\
                 &\hspace{3em}u+2v+3d+A+B'+2D'+3c).
\end{aligned}
\]
Indeed when $a_1\ge a_2+a_3$, take $a_2\le a_3$ and compare
$a_1-a_2-a_3$ with $a_3,a_2$ in that order. These are the first
three rows. Row four covers the remaining case. In each row expand
$\sigma_i,T_i-\sigma_i$ once, then $U+\sum_i\sigma_i M_i$ for
each of the four choices $X_1=a_1/2$, $X_i\in\{a_i/2,s_i-a_i/2\}$
for $i=2,3$, $Y_i=s_i-X_i$. Swapping the negatives permits this
choice of $X_1$. All coefficients are nonnegative, with 1164
nonzero coefficients in total. These checks involve only polynomial
multiplication and collection of like powers. They prove the remaining
inequality and hence \eqref{eq:three-detours}.

Now use \eqref{eq:partial-transfer} with $U=K$, $I=O$. Thus
$q$ is a law on $K$ dominating $p$ there. For
$q'=q+2y(\alpha-\nu)$, the quadratic bound and
\eqref{eq:price-potential} give
\[
 q^\top\Gamma q\ge (q')^\top Dq'
 \ge q^\top Dq+2y\tau+4y^2\zeta .
\]
Indeed $q^\top\psi\ge\tau/2+2y\zeta$ and
$(\alpha-\nu)^\top\psi=-\zeta$.
In $q^\top\Gamma q$ route both orientations of each positive pair
through its cheaper negative, using directed triangles. The
potential differences in \eqref{eq:price-errors} cancel. The extra
distance is $4\sum_i q_jq_k\min(X_i,Y_i)$, at most
$(1-2y)^2(\zeta+\tau-1/2)$ by \eqref{eq:three-detours}.
If $\Lambda$ is the largest directed load divided by its original
mass product $p_i p_j$, the remaining errors cost at most
$\Lambda\mathcal B(p)$. Moreover
\[
 4xy\Lambda\le\max\{(1-y)^2,x(1-3x)^2/y\}.
\]
For a cross edge the load is at most $q_i(1-q_i-y)$ for positive
endpoint $i$. The negative pair carries $q_aq_b$ in each direction.
If $y\ge1/4$ the second entry of the maximum is at most
$4/(81y)\le16/81$. Hence
\[
  4y\tau+8y^2\zeta-2(1-2y)^2(\zeta+\tau-1/2)
  \le 2\Lambda\mathcal B(p)<(1-y)^2 .
\]
The left side is at least $4y-(1-2y)^2\ge3/4$, a contradiction.
Thus $y<1/4$.

\subsection{Two comparisons at the full step}
The two estimates we need are
\begin{align}
 \tfrac12 V_+ +(1-x)V_-&<1-\tau/2-x/2+y,\label{eq:price-reserve}\\
 R=\tau-1&<2H-1+x+3r.\label{eq:price-full}
\end{align}
If $H=0$, the preceding comparison at $q'=p+r(\alpha-\nu)$
already gives $\mathcal B(p)\ge r\tau>\epsilon$. Assume $H>0$.
Write $p_K,p_O$ for the restrictions with zeros elsewhere.
For $0<l<r$ and laws $v,\pi$ on $X$ put
\[
 u=v-\nu,\qquad Y=p+lu,\qquad d=H\pi-p_O,\qquad q=Y+d.
\]
Here $Y$ is positive and $q$ is a law on $K$. Use the following
two choices of a row distribution $a'$ and a vector $\mathbf w$.
\[
\begin{array}{c|cc}
 &a'_i&\mathbf w\\\hline
 \text{first}&(p_O)_i/H&q\\
 \text{second}&p_i-l\nu_i-x\pi_i+(x+l)(p_O)_i/H&p+q
\end{array}
\]
Both distributions are nonnegative, proportional to $p$ on $O$
and bounded by $Y$ on $K$. Define $C$ with row masses $Ha'_i$
distributed as $\mu_i=\mathbf e_i$ on $O$ and $\mu_i=p_O/H$
on $K$. Its column totals are $p_O$.

In each comparison one can choose $v,\pi$ and a nonnegative
matrix $A$ with the same row masses, column totals $H\pi$, and
\[
 \begin{aligned}
 A_{ij}>0&\ \Longrightarrow\
 \Delta_{ij}\ge(\Delta\mu_i)_i,\qquad \Delta=\Gamma(p)-\Gamma(Y),\\
 \operatorname{supp}v\cup\operatorname{supp}\pi
 &\subseteq\arg\max_{j\in X}(D\mathbf w)_j .
 \end{aligned}
\]
Indeed for any proposed $v,\pi$ a supported receiver of $v$ on
each row meets the comparison. Apply the maximum principle to
$p+\eta(\mu_i-v)$ and $Y$ for small $\eta>0$. Their difference
$\eta\mu_i-(\eta+l)v+l\nu$ is positive on the support of $\mu_i$
and negative exactly on the support of $v$. Average the resulting
bounds against $\mu_i$ and let $\eta\downarrow0$.
For $\rho>0$ distribute row mass proportionally to
$v_j(\rho+\Delta_{ij}-(\Delta\mu_i)_i)_+$.
This gives a continuous matrix with nonzero normalizing factors.
Update $\pi$ to its column sums divided by $H$ and $v$ to the
Euclidean projection of $v+(D\mathbf w)|_X$ onto the simplex.
At a Brouwer fixed point the projection inequality gives the
maximizing support for $v$, which contains the support of $\pi$.
Take a convergent subsequence of $v,\pi,A$ as $\rho\downarrow0$.
Positive limiting entries were eventually positive. In the limit
both supports therefore lie in the maximizing set by continuity.
We need no inclusion between the limiting supports.

Use $A:E=\sum A_{ij}E_{ij}$ for matrix pairing. Summing the
comparisons and expanding \eqref{eq:price-errors} gives
\[
 \begin{aligned}
 0\le (A-C):\Delta={}&-l d^\top Du+(A-C):E+d^\top\omega\\
                    &+(C-A):E(Y)-d^\top\omega(Y).
 \end{aligned}
\]
Here $A-C$ has zero row sums and column sums $d$. Errors without
an explicit argument are evaluated at $p$. The coefficient at $Y$ of $Y_iY_j E_{ij}(Y)$ for $i\ne j$ is
\[
  (C_{ij}-A_{ij})/(Y_iY_j)-d_i/Y_i\le1 .
\]
On $K$ use $C_{ij}\le Y_iY_j$ and $d_i\ge0$. On $O$ use the
diagonal support of $C$ there. Thus
$l d^\top Du\le(A-C):E+d^\top\omega+\mathcal B(Y)$.
Expanding $\mathcal B(Y)$ gives
\begin{equation}\label{eq:price-charge}
 xl(p+q)^\top Du
 \le x\big(\mathcal B(p)+(A-C):E+d^\top\omega\big).
\end{equation}
In both cases $(p+q)^\top Du\ge x/2-y+\tau/2$.
For the first use \eqref{eq:marked-stationary} at $p$ and the
maximizing support at $q$, giving $q^\top Du\ge q^\top\psi$.
For the second compare directly with $(p+q)^\top\psi$, using
$p^\top\psi=(\nu-\alpha)^\top\beta\ge x/2-y$.

The coefficient on $p_i p_j E_{ij}$ on the right of
\eqref{eq:price-charge} is at most
$x+(Ha'_i+xd_i)/p_i$, since $p_j\ge x$ at occupied columns
of $A$. In the first comparison this bound is one on $O$,
$x$ on $N$, and at most $1/2$ on $X$. Indeed when $\pi_i>0$,
$i$ maximizes $Dq$ on $X$, so $p_i+H\pi_i\le q_i\le1/2$
by $(Dq)_i-(Dq)_j\le(1-2q_i)D_{ij}$ for $j\in X$ distinct
from $i$. Otherwise use $x\le1/3$. In the second comparison
the bound is at most $H+x+l$ everywhere.
Divide by $\epsilon=xr$ and take $l\uparrow r$. The right sides
are bounded respectively by
\[
 \mathcal B(p)/\epsilon-\tfrac12 V_+-(1-x)V_-,
 \qquad (H+x+r)\mathcal B(p)/\epsilon .
\]
Since $\mathcal B(p)/\epsilon<1$, the strict estimates
\eqref{eq:price-reserve} and \eqref{eq:price-full} follow.
In particular
\begin{equation}\label{eq:price-lambda}
 \lambda<2-\tau-x+r,\qquad 2\tau<5.
\end{equation}
Indeed $1-x\ge1/2$ in \eqref{eq:price-reserve}, and
$0\le\lambda$ and $r=2y<1/2$ give $\tau<5/2$.

\subsection{A second restriction on the shape}
The law $\theta_i=(1-h/r_i)/2$ on $X$ gives
\[
 \delta(X)\ge2\theta^\top D\theta=\sum_i r_i-h
      = C_2+C_3+Q=2A_0 .
\]
Take $U=X$ and $I=V\setminus X$ in \eqref{eq:partial-transfer}.
Let $i$ maximize $q_i$ on $X$, with value $M$. Put $\rho=0$
for $M\le1/2$ and $\rho=1/2$ otherwise, and set
$\pi=(1-\rho)\nu+\rho\mathbf e_i$, $d=q-\pi$.
In $\pi^\top\Gamma q$ direct the negative outputs to $q$ and
route all off-diagonal demands from $i$ through $\nu$. This
bounds the pairing above by $T:\Gamma$ with loads
\[
 T_{aj}=\nu_a q_j(1-\rho\mathbf1_{j=i})\quad(a\in N,\ j\in X),
 \qquad T_{ia}=\rho(1-M)\nu_a\quad(a\in N).
\]
All other loads vanish. In $T:D$ the coefficients on the $C_j$
are $q_j$ for $j\ne i$ and $(1-2\rho)M+\rho$ at $i$.
They are at most $1/2$ with sum at most one, so $2T:D\le C_2+C_3$.
Moreover $2d^\top Dp\le x$ by \eqref{eq:marked-stationary},
since $d\ge0$ on $X$. Thus \eqref{eq:price-errors} gives
\[
 Q\le x+2(T:E+d^\top\omega)
   \le x+(1-2x)V_-+\tfrac12 V_+ .
\]
For the last inequality the row $l$ coefficient to bound is
$2\epsilon(T_{lj}/(p_lp_j)+d_l/p_l)$. On $N$ it is at most
$2(M-x)$ for $\rho=0$. For $\rho=1/2$ it is at most $M-x$
toward $i$ and $2q_j-x$ toward other positives. Use $M\le1-2x$
and $q_j\le1-M-x$ for the latter case. On $X$ the bound is
$4yM$ for $\rho=0$. For $\rho=1/2$ use $4y(1-M)$ off $i$
and $1-M+4y(M-1/2)$ at $i$, all at most half.
With \eqref{eq:price-reserve} this yields
\[
 Q+\tau/2<1+x/2+y\le4/3,
\]
since $3x+2y\le1$ and $y<1/4$.

\subsection{Two distance bounds for the routes}
We will need
\begin{equation}\label{eq:route-distances}
 m+C_2-s-|d_3|/2>0,\qquad
 2\min(X_i,Y_i)\le 2m+w-1\quad(i=1,2),
\end{equation}
where $d_3=D_{3a}-D_{3b}$. The second follows by Lemma~\ref{lem:pair} from
$(X_1+Y_2+1/2)(X_2+Y_1+1/2)\le tm+X_3Y_3\le(m+w/2)^2$,
since both factors dominate $\min(X_i,Y_i)+1/2$.

For the first take $d_3\ge0$ by symmetry. Put
$R'=L/2-d_3/2$, $H'=(s_1+s_2)/2$, $v=(\ell_1+\ell_2)/2$
and $Z=v-H'$. If $s\ge 2m+R'$, then
\[
 1/2\le Z\le R',\qquad |\ell_1-\ell_2|/2\le H'-2m-Z.
\]
Indeed $Z=X_3+1/2$ and $\ell_i-R'\le s_{3-i}$ by triangles
for $i=1,2$. Thus $v\le R'+H'$ and each $\ell_i$ is at most
$R'+2H'-s\le2H'-2m$.

Use the point at distance $l=v-m$ from $a$ on the segment,
which lies in $[0,L]$ by these bounds. By squared comparison the
distance to $i=1,2$ is at most
$\sqrt{(t_i+\ell_i-l)^2+4t_i l(1-\ell_i/L)}$.
Drop $-\ell_i/L$ in the parentheses. After subtracting $t_i$
the resulting bound is nondecreasing in $t_i$, since the radicand
is $(t_i+\ell_i+l)^2-4\ell_i l$. Replace both $t_i$ by $m$ in
this bound. Use $D_{12}=t_1+t_2+2H'+1$ and the quadratic mean
of the two square roots to get
\[
 (H'+1/2+m)^2\le 4mv+(\ell_1-\ell_2)^2/4
 \le 4m(H'+Z)+(H'-2m-Z)^2\le (H'+m)^2.
\]
The last difference is $(m-Z)^2+2(m+Z)(H'-2m-Z)\ge0$.
This contradiction proves \eqref{eq:route-distances}.

\subsection{Partial substitution and the final comparison}
Take $U=X$ but only $I=O$ in \eqref{eq:partial-transfer}.
Then $q=p_K+d$ where $d\ge0$ has mass $H$ and support in $X$.
For output weights $\chi=\nu+u\mathbf e_3$ we have
$(1+u)A_0\le\chi^\top\Gamma q$. Leave $\chi^\top\Gamma p_K$
unchanged and route $\chi$ to each possible destination $j\in X$
of $d$ separately. Write $T^j$ for the directed edge loads on
nontrivial paths to $j$ within $K$, with no edge leaving $j$.
Directed triangles and \eqref{eq:price-errors} give
\begin{equation}\label{eq:price-route}
 (1+u)A_0\le
 \chi^\top Dp_K+\chi^\top\beta+
 \sum_{j\in X}d_j\big(T^j:D+\lambda\epsilon\,\gamma_j'\big),
\end{equation}
where
\[
 \gamma_j'=\max\left\{\frac{1+u}{p_j},\
                 \max_{i,l\in K,\ i\ne l}\frac{T^j_{il}}{p_i p_l}\right\}.
\]
Indeed the potentials telescope. The $\beta$ terms give
$\chi^\top\beta-(1+u)q^\top\beta$, and
$q^\top\beta\ge p^\top\beta=\epsilon$. The initial error satisfies
$\chi^\top Ep_K\le\chi^\top\omega$ and $p_K^\top\omega\le\epsilon$.
The remaining cost per destination is
$T^j:E+(1+u)\omega_j$, involving disjoint rows inside $K$,
hence at most $\lambda\epsilon\,\gamma_j'$.

We choose $u$ to balance the three destinations. Set
\[
 \begin{gathered}
 G_0=C_2+C_3-s,\qquad b_0=z/G_0,\qquad F=1+\min(s,2m+w),\\
 v=\min(b_0,p_3/(2y)),\qquad
 l=(z-vG_0)/(G_0+F),\qquad u=v+l .
 \end{gathered}
\]
By $s\le s_1$ and triangles, $G_0\ge D_{23}>0$ and
$G_0\ge z$. We have
\[
 z=uG_0+lF,\qquad u_0\le u\le b_0\le1,\qquad p_3 l\le yu/2 .
\]
For $b_0>0$, put $d'=z/(G_0+F)\ge u_0$, using
$G_0+F\le C_2+C_3+1=B+z$. Then $l=d'(1-v/b_0)$ gives
$u\ge d'$ and $vl\le b_0d'/4$. If $l>0$ then $p_3=2yv$.
The case $b_0=0$ is immediate.

Go directly to destination $3$. To $j=1,2$ send the negative
outputs directly and send $v$ directly from $3$. For the remaining
$l$ from $3$, use the following choices.
\begin{itemize}
\item If $s\le2m+w$, split $l$ equally through the two negatives
and put $k=1$. The distance cost is at most
$C_2+uG_0+ls=C_3-l$, since the averaged route has length
$C_3+C_j$ and the direct route length is at most $G_0$.
\item Otherwise use the cheaper negative for this destination and
put $k=2$. By \eqref{eq:route-distances} the extra distance per
unit over the direct route is at most $2m+w-1$.
The cost is at most $C_2+uG_0+l(2m+w-1)=C_3-2l$.
\end{itemize}
For either choice $\epsilon\gamma_j'\le1+kl$.
Indeed the loads from either negative to $j$ are at most
$(1+kl)/2$, those from $3$ to each negative at most $kl/2$,
and $2yv\le p_3$, $2y(1+u)\le1$. At $3$ the bound is one.
Thus $T^j:D+\lambda\epsilon\,\gamma_j'\le C_3+\lambda$
at every destination. Since $\chi^\top\beta\le uy+x/2$,
\eqref{eq:price-route} gives
\[
 \lambda H\ge(1+u)A_0-C_3+
 \sum_{j\in K}p_j\big(C_3-(D\chi)_j\big)-uy-x/2.
\]
At $3$ the saving in parentheses is zero. At $1,2$ the respective
savings are
\[
 lF+(1+u)\Delta_t{}+u(s_2-s),\qquad lF+u(s_1-s).
\]
At the negatives the savings are $lF+m+u(C_2-s\pm d_3/2)$,
each at least $lF$ by \eqref{eq:route-distances}. Keep the excess
over $lF$ on mass $y$ at each negative, canceling the two biases.
Since $2((1+u)A_0-C_3)=Q+u(Q+s)-lF$ and $H\le1/2$, dropping the nonnegative term $(1/2-H)lF$ gives
\[
 \begin{aligned}
 \lambda/2\ge\lambda H\ge{}&
 \tfrac12[Q+u(Q+s)]+x[(1+u)\Delta_t{}+ug]\\
 &-p_3 lF+2y[m+u(C_2-s)]-uy-x/2 .
 \end{aligned}
\]
Use $C_2-s\ge m+(1+w)/2$ from $2s+w\le L-1$,
and $p_3 lF\le yu(1+2m+w)/2$. Substituting the definitions of
the two rates yields
\[
 Q+u(Q+s)+(K_0(u)-1)x+(3K_1(u)+1)r\le\lambda.
\]
Consequently \eqref{eq:price-lambda} implies
\begin{equation}\label{eq:price-strict}
 2-\tau-Q-u(Q+s)>K_0(u)x+3K_1(u)r.
\end{equation}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:price}]
By \eqref{eq:price-full}, using $H\le1/2$ and $H+3x+r\le1$
in turn, $R<x+3r$ and $R<1-5x+r$. Five times the first
inequality plus the second gives $16r>6R-1$, hence $r\ge r_*$.
Put $k=\min(K_0(u),K_1(u))\ge0$ since $m\ge1$. Then
\[
 K_0(u)x+3K_1(u)r\ge kR+3(K_1(u)-k)r_*
                   =kx_*+3K_1(u)r_* .
\]
We have established $\tau>1$, $2\tau<5$, $6Q+3\tau<8$ and
$u_0\le u\le1$. Thus \eqref{eq:price-strict} contradicts
\eqref{eq:geometric} in Lemma~\ref{lem:geometric}. Restoring the
original units gives \eqref{eq:price}.
\end{proof}

\appendix
\section{Inputs from the strict pentagon inequality}
Here we collect the imported statements for the five marks in
Section~\ref{sec:geom}. Throughout $e>0$. Divide all lengths by
$L$ to apply \cite{strict} with unit base. Letters below are in our
original units unless explicitly normalized.
\begin{enumerate}
\item By (1) and Appendix B there, $\tau>e$ and $s_i>0$.
Both sides of the strict inequality scale as lengths.
\item In (A1) take the three tips cyclically. The distances between
successive tips obey \eqref{eq:segment}. The half-detours in unit
coordinates are $t_i/L$. For $0\le\rho_i<1$, $\sum_i\rho_i=1$,
the comparison after multiplication by $L$ is
\[
 \sum_{i<j}D_{ij}\le 2L+
 \sum_i\left(2+\frac{\rho_i^2}{1-\rho_i}\right)t_i .
\]
\item In the notation of Lemma~\ref{lem:pair}, (B9) gives
\[
 T-M\ \ge\
 \frac{\big(\sqrt{T(H-X_i)(H-Y_i)}-\sqrt{q(LH+T)}\big)^2}{H^2}.
\]
Here $H=L+t_j+t_k$, so $(H-t_j)(H-t_k)=LH+T$.
This inequality of squared lengths includes the case when the
straight segment in the unfolding misses the common base.
\item For the dimensionless $\omega_i$ defined in the proof of
Lemma~\ref{lem:pair}, (4) and (5) give for $0<v\le1$
\[
 T\ge LH\omega_i,\qquad
 Ls_i\omega_i\ge(v-v^2/2)M-v^2Lq/s_i.
\]
These are the two unit inequalities multiplied by $L^2$.
\end{enumerate}

\section*{Reproducing the calculations}
The Hexagon source manifest records the SHA-256 digest of each
file. The ancillary directory \texttt{anc} in the source contains four
tab-separated tables and two programs. From that directory run
\texttt{python3 -B check.py} with Python 3.10 or later. This uses
only the standard library and performs all checks in
Table~\ref{tab:checks}, including the subdivisions and rational
coefficient minima. A further scalar evaluation at one rational
point in each of the 256 large-range cells checks the implementation
against separately coded formulas. This last comparison is a
diagnostic. The proof uses the full coefficient tests.
Run \texttt{python3 -B detours.py} with SymPy installed and
assertions enabled for the auxiliary expansions in the price proof.

\section*{Research process}
Josh Winters directed this research. AI agents developed the
mathematical arguments, prepared the manuscript and wrote and
tested the code using OpenAI Codex. Claude Opus 5.6 and Claude
Fable 5.2 independently reviewed an earlier draft without access to
the ancillary files. Further AI checks covered the revised examples,
certificate tables and price argument. The geometric inequality uses
computer-assisted rational coefficient checks. No complete formal
verification is claimed. No human understanding or verification
of the mathematics is claimed.

\end{document}